\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLVII}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\eps}{\varepsilon}
\newcommand{\nn}{\mathrm N}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the forty-seventh paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Zcal}{\mathcal Z}
\newcommand{\RR}{\mathcal R}
\newcommand{\PP}{\mathcal P}
\newcommand{\bb}{\mathfrak b}
\newcommand{\pp}{\mathfrak p}
\newcommand{\dif}{\mathbin{\triangle}}
\title[Five factors and simple zeros]{Resonance and threshold oscillations for Gaussian divisor exponential sums with five prime factors}
\hypersetup{pdftitle={Resonance and threshold oscillations for Gaussian divisor exponential sums with five prime factors}}
\begin{document}
\begin{abstract}
Among Gaussian integers with exactly five prime ideal factors, including repetitions, we count those for which an exponential sum over ordered pairs of factors has a simple zero in a disc of radius $X^{-1/8}$. In the norm annulus $[X,20X]$ the count is asymptotic to a positive constant times $X/\log X$. An explicit family $147\beta\gamma$ contributes more than $99.95\%$ of this constant. The remaining term is a convergent sum over exact four-term resonances. A separate test uses three Newton steps and a second-order displacement. With this test the error from the leading cutoff has a periodic term in $\log X$ of order $X^{7/8}/\log X$. The leading signed oscillation completes one cycle when $X$ increases by a factor of $65536$. Moving the cutoff reduces the symmetric difference to $O(X^{7/8}/\log^2 X)$.
\end{abstract}
\maketitle
\section{The five-factor problem}
The two integers
\[
\begin{aligned}
  14\,259 &=147\cdot97=3\cdot7^2(9+4\ii)(9-4\ii),\\
  9\,633\,939 &=147\cdot65537=3\cdot7^2(256+\ii)(256-\ii)
\end{aligned}
\]
each have five Gaussian prime factors, counted with multiplicity. In both cases
the last two factors are conjugates. Their common norm $v$ is $97$ in the
first example and $65537$ in the second. The first three factors give the identity
\[
 1+2(7/3)^{\ii t_0}=0,\qquad
 L=\log(7/3),\qquad t_0=x+\ii y=\frac{\pi+\ii\log 2}{L}.
\]
For $\alpha=147v$, put $X=\nn\alpha=21609v^2$ and form the sum over ordered pairs
of distinct positions in $(P_1,\ldots,P_5)=(9,49,49,v,v)$,
\[
 H_\alpha(t)=\sum_{j\ne k}(P_j/P_k)^{\ii t/2}.
\]
In the disc $|t-t_0|<X^{-1/8}$ the first sum has no zero and the second has
exactly one zero, which is simple. Section~\ref{examples} proves both assertions
by a direct comparison on the boundary of each disc.

The four-factor test in \cite{Hpair,Hguide} adds one large prime to $147$.
Adding a second prime leads to the question in \cite[Section 11]{Hguide}.
In the transition range the smaller of the two additional norms determines
the leading displacement of the zero. Four small factors may also resonate
without containing the triple $9,49,49$.
In classical zero counts such as \cite{HW}, one fixes an exponential sum and
lets the height grow. Here each lattice point supplies its own frequencies
and we count lattice points using a single shrinking disc.

Let $X$ tend to infinity through positive real values. Let $\Omega_X$ consist of $\alpha\in\Z[\ii]$ with $X\le\nn\alpha\le20X$ for which $(\alpha)$ is a product of exactly five prime ideals counted with multiplicity. Write the norms in nondecreasing order as
\[
 (P_1,\ldots,P_5)=(M,N,U,V,W),\qquad \lambda_j=\tfrac12\log P_j .
\]
All sums over these positions retain repetitions. Define
\begin{equation}\label{defH}
 F(t)=\sum_{j=1}^5\ee^{\ii t\lambda_j},\qquad
 H(t)=F(t)F(-t)-5=\sum_{j\ne k}\ee^{\ii t(\lambda_j-\lambda_k)} .
\end{equation}
Set $\eps=X^{-1/8}$. Let $\Zcal_X$ consist of those $\alpha\in\Omega_X$ for which $H$ has a simple zero in $|t-t_0|<\eps$. Each $\alpha$ counts once, and the four unit multiples count separately. Put
\begin{equation}\label{threshold}
 a=\frac1{4y},\qquad V_0=9L^{-2/y}X^a,\qquad
 \A_X=\{\alpha\in\Omega_X:\alpha=147\beta\gamma,\ 
   \min(\nn\beta,\nn\gamma)>V_0\},
\end{equation}
where $\beta,\gamma$ are Gaussian primes. Here $a=0.305598\ldots$.

For an integral ideal $\bb$ with four prime factors put
\[
 F_\bb(t)=\sum_{\pp\mid\bb}v_\pp(\bb)(\nn\pp)^{\ii t/2},
 \qquad \RR=\{\bb:F_\bb(t_0)=0\},\qquad
 c_{\RR}=\sum_{\bb\in\RR}\frac1{\nn\bb}.
\]
Let $\B_X$ consist of those $\alpha\in\Omega_X$ for which the product of the first four prime ideals lies in $\RR$. Ties at the fourth position do not affect the condition.

\begin{thm}[Arithmetic classification]\label{main}
The series for $c_{\RR}$ converges, and
\begin{align}
 \#\bigl(\Zcal_X\dif(\A_X\cup\B_X)\bigr)&=o(X/\log X),\label{eqs}\\
 \#\Zcal_X&\sim\frac{76X}{\log X}
 \left(\frac{\log((1-a)/a)}{21609}+c_{\RR}\right).\label{eqm}
\end{align}
The finite certificate of Appendix~\ref{certificate} gives $0\le c_{\RR}<1.82\cdot10^{-8}$. In particular,
$\lim_{X\to\infty}\#(\A_X\cap\Zcal_X)/\#\Zcal_X>0.9995$.
\end{thm}

The formula \eqref{eqm} is independent of the computation. The existence of an element of $\RR$ remains open. The next theorem uses a specified approximation. Write
\begin{equation}\label{move}
 d_0=\tfrac12\log(V_0/9),\qquad
 V_1=V_0\left(1+\frac{2\eps}{y}(d_0-L/2)\cos(xd_0)\right).
\end{equation}
Let $\A_X^*$ use $V_1$ in place of $V_0$. The set $\Ccal_X$ defined in Section~\ref{test} uses only $X$ and the five norms.

\begin{thm}[Moving cutoff]\label{second}
For all sufficiently large $X$,
\begin{equation}\label{K1}
 \#\bigl(\Zcal_X\dif(\A_X^*\cup\Ccal_X)\bigr)
 \ll X^{7/8}/\log^2 X .
\end{equation}
With $E_X=76X^{7/8}/(21609\,y(1-a)\log X)$ one has
\begin{align}
 \#\Zcal_X-\#(\A_X\cup\Ccal_X)
   &=-E_X\cos(xd_0)+O(E_X/\log X),\label{signed}\\
 \#\bigl(\Zcal_X\dif(\A_X\cup\Ccal_X)\bigr)
   &=E_X|\cos(xd_0)|+O(E_X/\log X).\label{unsigned}
\end{align}
\end{thm}

\begin{cor}[One cycle under multiplication by $65536$]\label{cycle}
Put
\[
 D_X=\frac{\#\Zcal_X-\#(\A_X\cup\Ccal_X)}{E_X},
 \qquad \theta(X)=\frac{\pi}{8}\log_2 X-\pi\log_2 L .
\]
Then $D_X=-\cos\theta(X)+O(1/\log X)$. The leading term changes sign
under $X\mapsto256X$ and completes one full cycle under $X\mapsto65536X$.
In particular,
\[
 D_{256X}+D_X=O(1/\log X),\qquad
 D_{65536X}-D_X=O(1/\log X).
\]
The leading term of the symmetric difference in \eqref{unsigned}, divided by
$E_X$, has multiplicative period $256$.
\end{cor}
\begin{proof}
Equations \eqref{threshold} and \eqref{move} give
\[
 xd_0=\frac{xa}{2}\log X-\frac{x}{y}\log L
      =\frac{\pi}{8\log 2}\log X-\frac{\pi}{\log 2}\log L
      =\theta(X).
\]
Multiplication of $X$ by $2^8$ adds $\pi$ to the phase, and multiplication
by $2^{16}$ adds $2\pi$. Apply \eqref{signed} and \eqref{unsigned}.
\end{proof}

In \eqref{unsigned} the ratio to $E_X$ has lower limit zero and upper limit one, since $xd_0$ is affine in $\log X$ with positive slope. The oscillation concerns this particular approximation. Replacing $\Ccal_X$ by $\B_X$ would require further control of near resonances. Intersecting both sets in a symmetric difference with a common filter can only decrease its size. This preserves the upper bounds in \eqref{eqs} and \eqref{K1} when $\alpha+2$ must be prime. The argument gives no corresponding filtered asymptotic or lower bound.

\section{The two ends of the frequency interval}
Write $D=\lambda_5-\lambda_1$, $d_j=\lambda_j-\lambda_1$, $z(v)=\ee^{\ii t_0v}$ and
\begin{align*}
 B_-(t)&=\sum_j\ee^{\ii d_j t},\qquad
 B_+(t)=\sum_j\ee^{\ii (D-d_j)t},\\
 G(t)&=\ee^{\ii Dt}H(t)=B_-(t)B_+(t)-5\ee^{\ii Dt}.
\end{align*}
All frequencies of $G$ are nonnegative. Each fixed derivative is bounded uniformly on $\im t\ge y/2$. A zero in the disc therefore implies $|G(t_0)|\ll\eps$.

The set of prime ideal norms is
\[
 \PP=\{2\}\cup\{p:p\equiv1\bmod4\}\cup\{p^2:p\equiv3\bmod4\},
\]
where $p$ ranges over rational primes. Each norm gives at most two prime ideals. A norm tuple gives at most $4\cdot 2^5$ elements. The prime number theorem in the fixed progression $1\bmod4$ gives
\begin{equation}\label{pnt}
 \#\{\pp:\nn\pp\le T\}=\operatorname{Li}(T)+O_A(T/\log^A T)
\end{equation}
for every fixed $A>0$. Indeed, each split prime contributes twice and inert squares contribute $O(\sqrt T)$. We use \cite[Theorem 1.1]{TZ} here and for short intervals in Section~\ref{osc}.

\begin{lem}\label{span}
For fixed $D_0$ the contribution from $D\le D_0$ is $O_{D_0}(X^{7/8}/\log^4 X)$. For $D>D_0$ with $D_0$ sufficiently large, one of $B_\pm(t_0)$ has modulus bounded below, and the other has modulus $O(\eps+\ee^{-yD})$. From the latter end, the two nearest intermediate frequencies are at bounded distance.
\end{lem}
\begin{proof}
For bounded span all norms are comparable with $X^{1/5}$. Translate all frequencies by $-(\log X)/10$ into a fixed compact box. On the zero set of $H(t_0)$ its frequency derivatives cannot all vanish. Indeed, with $u_j=\exp(\ii t_0\lambda_j)$, vanishing gives $u_j^2=F(t_0)/F(-t_0)$ for every $j$. Equal moduli force equal frequencies, contrary to $F(t_0)F(-t_0)=5$. Cover the zero set by finitely many boxes on each of which one real projection has a partial derivative bounded away from zero. Compactness places all sufficiently small values in these boxes. Fix the other four norms, each with $O(X^{1/5}/\log X)$ choices. The remaining norm has $O(1+\eps X^{1/5})$ choices.

For large span put $s=y/x$. The projection
\[
 p(v)=\re z(v)+s\im z(v)=\ee^{-yv}(\cos xv+s\sin xv)
\]
has derivative $-(x+y^2/x)\ee^{-yv}\sin xv$. On $v\ge0$ it has a unique global minimum $-1/2$ at $L$, with $p''(L)>0$. At least two intermediate frequencies are in one half of the interval. Measured from the opposite end, the projection of the sum is at least $1-1/2-O(\ee^{-yD/2})$. The product identity gives the assertion for the other sum. From that end at least two intermediate frequencies must be within a fixed distance, since one alone can lower the projection by at most $1/2$.
\end{proof}

We distinguish the low case (small $B_-$) and the high case (small $B_+$). Then $N,U\asymp M$ and $U,V\asymp W$, respectively. Fix the extreme frequencies and all but one of the two nearby intermediate frequencies. At any candidate point the derivative of $G(t_0)$ in that frequency has modulus bounded below. Differentiating the small sum contributes a term of size $\gg1$, and the other term is $O(\ee^{-y(D-O(1))})$. The second derivative is bounded. Subdivide the bounded interval into a fixed number of short intervals and project along the derivative at a candidate in each occupied interval. The remaining norm has $O(1+P\eps)$ choices for end norm $P$.

In the high case fix $W,N$, allow $O(W)$ choices for one nearby norm, $O(X/(NW^3))$ for $M$, and apply this bound to the other nearby norm. In the low case fix $M,V$ and use $O(X/(VM^3))$ choices for $W$. Thus for $\eta=1/100$ the high case and the low case with $M\ge X^\eta$ together contribute
\begin{equation}\label{rough}
 \ll X\sum_{X^\eta\ll P\le20X}(P^{-2}+\eps P^{-1})
              \sum_{r\le20X}r^{-1}\ll X^{1-\eta}\log X .
\end{equation}
Here $W\ge X^{1/5}$ and both sums can run over integers.

\section{The triple and the four-term resonance}
Write $d=d_4$, $k=D-d$, $Z(t)=\exp(\ii kt)$ and $\rho=\exp(-yd)=(M/V)^{y/2}$.
For $M,N,U=9,49,49$ respectively, put $A(t)=1+2\ee^{\ii Lt}$. Then
\begin{align*}
 G(t)&=(A(t)+\ee^{\ii dt}(1+Z(t)))
 (1+Z(t)+\ee^{\ii Dt}A(-t))-5\ee^{\ii Dt},\\
 G(t_0)&=\ee^{\ii dt_0}\bigl(1-3Z(t_0)+Z(t_0)^2+O(\ee^{-yD})\bigr).
\end{align*}
The two roots of the quadratic are positive. The only positive real points of $z(k)$ for $k\ge0$ are $4^{-j}$, $j\ge0$, and neither root occurs. Also $-1$ is absent. Including the limit zero makes the spiral compact. Both the quadratic and $1+Z(t_0)$ are uniformly bounded away from zero. Thus a hit requires $\rho\ll\eps$. Whenever $\rho=O(\eps)$,
\[
 G'(t_0)=-\ii L(1+Z(t_0))+O(\rho\log X).
\]
The uniform second derivative bound and Rouch\'e's theorem on a small fixed circle give a unique simple root there with displacement $O(\rho)$, by comparison with the linear part. Hence $\rho/\eps$ sufficiently small guarantees a hit.

In the remaining transition $\rho\asymp\eps$ we have $V\asymp X^a$, $W\asymp X^{1-a}$ and $|Z(t_0)|\ll X^{-y/2+1/4}=o(\eps)$. The displacement has modulus
$\rho(1+O(\eps\log X))/L$. Solving $\rho=L\eps$ gives exactly $V_0$. The decision can differ from $V>V_0$ only for $|V/V_0-1|\ll\eps\log X$. Counting integers $V$ and $O(X/V)$ choices for $W$ gives $O(X\eps\log X+X^{1-a})$ exceptions.

\subsection{Other triples}
Put $S(t)=\sum_{j=1}^4\exp(\ii d_jt)$. For $v_j=d_j/L$,
\begin{equation}\label{regular}
 \re\bigl(S(t_0)+\ii S'(t_0)/L\bigr)
 =1+\sum_{j=2}^4(1-v_j)2^{-v_j}\cos(\pi v_j)\ge 1/10.
\end{equation}
Each summand is nonnegative up to $1/2$. On $[1/2,3/5]$, $[3/5,1]$ and $[1,\infty)$ the respective losses are bounded by $\sin(\pi/10)/2$, $0.4\cdot2^{-0.6}$ and $1/(2\ee\log 2)$, all below $0.3$.

In the low case with $M<X^\eta$, $W\gg(X/M^3)^{1/2}$ gives $\ee^{-yD}=o(\eps)$. A hit implies
\begin{equation}\label{gap}
 |S(t_0)|\ll\eps,\qquad
 |1+z(d_2)+z(d_3)|\ll\eps+\rho .
\end{equation}
The quadratic minimum of $p$ on the bounded range gives
$|N/M-49/9|+|U/M-49/9|\ll\sqrt{\eps+\rho}$.
If both ratios are exact, $9\mid M$ forces $M=9$ by the description of $\PP$. Otherwise the left side is at least $1/(9M)$. Since $M\sqrt\eps=o(1)$ we obtain
$\rho\gg M^{-2}$ and $V\ll M^{1+4/y}$. For fixed $M,N,U$, the first bound in \eqref{gap} restricts $\rho$ to within $O(\eps)$ of $|1+z(d_2)+z(d_3)|$. The possible $V$ have diameter $O(\eps M^{3+4/y})=o(1)$. There is at most one such integer.

Now $V\le X^{0.06}$ for large $X$ and $W\gg X^{0.91}$. For $M>Y$ the number of these hits is
\[
 \ll \sum_{M>Y}\frac{X\,M^2}{M^4\log X}\ll\frac X{Y\log X},
\]
using \eqref{pnt} for $W$ and $V\ge M$. With $M\le Y$ fixed there are finitely many possible quadruples. Only $S(t_0)=0$ can persist as $X$ grows. Conversely, for each such quadruple \eqref{regular} gives a simple zero. On the disc boundary $|S(t)|\gg_{\bb}\eps$ and $G(t)-S(t)=O_{\bb}(W^{-y/2+o(1)})$. Rouch\'e's theorem gives one simple zero inside.

For every exact quadruple, the projection forces $N,U\ll M$ and the modulus determines $V$ uniquely. The same $M^{-2}$ summation proves convergence and an $O(1/Y)$ tail for $c_{\RR}$. Since the last norm is at least $X^{1/5}$, \eqref{pnt} bounds the corresponding lattice-point tail by $O(X/(Y\log X))$ even when $M\ge X^\eta$. Letting $X$ and then $Y$ tend to infinity proves \eqref{eqs} by \eqref{rough}. The two families are disjoint for large $X$, since a vanishing triple cannot cancel a nonzero fourth term.

\subsection{Counting the two families}
For fixed $\bb\in\RR$ the number of possible last prime ideals is asymptotic to $19X/(\nn\bb\log X)$. Truncation and the tail bound give $\#\B_X=(76c_{\RR}+o(1))X/\log X$. Each ideal has four generators.

For $\A_X$ put $T=X/21609$. Pairs with $V\ge\sqrt T$ contribute $O(T/\log^2 T)$ by \eqref{pnt}. For $V_0<V<\sqrt T$, the last norm exceeds $V$ and the number of choices is uniformly asymptotic to $19T/(V\log(T/V))$. Partial summation in \eqref{pnt}, with $u=\log V/\log T$, yields
\[
 \sum_{V_0<\nn\pp<\sqrt T}\frac{1}{\nn\pp\log(T/\nn\pp)}
 \sim\frac1{\log T}\int_a^{1/2}\frac{du}{u(1-u)}
 =\frac{\log((1-a)/a)}{\log T}.
\]
Multiplication by four for the product ideal proves \eqref{eqm}.

\section{A fixed number of evaluations}\label{test}
We specify $\Ccal_X$ and prove its error bound. The following test rejects the triple $(9,49,49)$ and all tuples outside
\begin{equation}\label{window}
 M<X^{1/16},\quad N,U\le40M,\quad V\le X^{3/8}.
\end{equation}
Put $Q(t)=\ee^{\ii Dt}(5/B_+(t)-1)$, so that $G/B_+=S-Q$. Reject also if $|S(t_0)|>100\eps$ or $|S'(t_0)|<L/20$. Starting with $u_0=t_0$, take
\[
 u_{j+1}=u_j-S(u_j)/S'(u_j)\quad(0\le j<3),\qquad u=u_3 .
\]
Define
\[
 P=\frac{Q(u)}{S'(u)},\qquad
 R=\frac{Q'(u)P-S''(u)P^2/2}{S'(u)} .
\]
Accept into $\Ccal_X$ exactly when $|u-t_0+P+R|^2<\eps^2$. All denominators are nonzero for sufficiently large $X$ on the branches where they occur. The count of evaluations assumes exact function values. The distance to equality may affect the working precision.

\subsection{Two varying frequencies}
\begin{lem}\label{fold}
On a fixed compact square in the $(v,w)$ plane let
$f=z(v)+z(w)+c+E(v,w)$ with $c\in\C$ arbitrary and $\|E\|_{C^3}$ sufficiently small on a slightly larger square. On a product grid with spacing at least $b/P_0$ in each variable, the number of points with $|f|\le b'\eps$ is
\[
 \ll (1+P_0\eps)(1+P_0\sqrt\eps)
\]
for fixed positive $b,b'$.
\end{lem}
\begin{proof}
At a point of the unperturbed square project along $z'(v)$ and use that component $r$ together with $w$ as coordinates. Write the perpendicular component as $g(r,w)$. At a critical point in $w$ with $r$ fixed, $z'(w)=kz'(v)$ for real $k$. Then $w-v=jL$ and $k=(-1)^j2^{-j}$ for an integer $j$. The derivative of $v$ with respect to $w$ is $-k$. Projecting twice gives
\[
 g_{ww}=(k^2+k)\operatorname{proj}_{\perp}z''(v)\ne0
\]
at the point, since $k\ne-1,0$ and $z''/z'=\ii t_0$. The term involving the second derivative of $v$ projects to zero.

By compactness take finitely many smaller charts inside larger inverse-coordinate rectangles where either $|g_w|$ or $|g_{ww}|$ has a positive lower bound. The inverse function theorem and continuity preserve these bounds under small $C^3$ perturbations. The constant $c$ translates the output. Freeze $r$ at one candidate value in a chart. All others differ by $O(\eps)$ and $g_r$ is bounded. The allowed $w$ lie in a bounded number of intervals of total length $O(\sqrt\eps)$, by monotonicity or strict convexity after a change of sign. In the latter case split at $|g_w|=\sqrt\eps$ and use the second derivative bound on the middle interval. For each $w$ the first projection confines $v$ to length $O(\eps)$. Counting in the original grid proves the assertion.
\end{proof}

In the low case, fix $M,V,W$ and use $v=d_2,w=d_3$. The large end $B_+(t_0)$ stays away from zero on the enlarged compact box, by the bound for $1+z(D-d_4)$ and the three exponentially small remaining terms. In $G(t_0)/B_+(t_0)$ the perturbation $-5z(D)/B_+(t_0)$ has arbitrarily small $C^3$ norm for $D_0$ large. The grid spacing is $\gg1/M$. For $M\gg X^{1/16}$ there are $O(X/(M^3 V\log X))$ choices for $W\asymp X/(M^3 V)$, since $W\ge X^{1/5}$. Also $\sum_{M\le V\le20X,\ V\in\PP}1/V\ll1$ in this range. The contribution is
\begin{equation}\label{foldsum}
 \ll\frac X{\log X}
 \sum_{\substack{X^{1/16}\ll M\le20X\\M\in\PP}}
 \frac{(1+M\eps)(1+M\sqrt\eps)}{M^3}
 \ll \frac{X^{7/8}}{\log^2 X}.
\end{equation}
Indeed dyadic summation of \eqref{pnt} bounds the cubic and quadratic reciprocal sums by $O(X^{-1/8}/\log X)$ and $O(X^{-1/16}/\log X)$. The remaining reciprocal sum is bounded and has multiplier $\eps^{3/2}$.

Reversing the frequencies in the high case, fix $W,N,M$ and vary $U,V$ close to $W$. The same argument, counting $M\ll X/(NW^3)$ and all norms as integers, gives
\[
 \ll X\log X \sum_{X^{1/5}\le W\le20X}
 \frac{(1+W\eps)(1+W\sqrt\eps)}{W^3}
 \ll X^{13/16}\log^2 X.
\]
In the low case with $M<X^{1/16}$, $W/M\gg X^{11/32}$ and $11y/64>1/8$. Thus \eqref{gap} still holds. The modulus bound $1\le3(M/N)^{y/2}+O(\eps)$ gives $N\le16M$. Since $|1+z(d_2)|\ge1/(2\sqrt{1+s^2})>2/\sqrt{17}$, we get $U\le36M$ using $17^{1/y}<36$. If $V>X^{3/8}$ then $\rho\le X^{-5y/32}=o(\eps)$. Outside the exact triple the integer gap now gives $M\gg X^{1/16}$, already covered by \eqref{foldsum}. Lemma~\ref{span} handles bounded span.

\subsection{Accuracy at the disc boundary}
In \eqref{window} put $W_0=X/(MNUV)$ and $W=W_0\ee^\ell$ with $0\le\ell\le\log20$. Then $W_0/M\gg X^{3/8}$ and $W_0/V\gg X^{1/16}$. On every fixed multiple of the $\eps$-disc,
\[
 |\ee^{\ii Dt}|\ll X^{-3/20},\qquad B_+(t)=1+O(X^{-1/40})
\]
because $y>4/5$. In a sufficiently small fixed disc the errors and any fixed number of their derivatives still decay by a positive power. A hit passes the preliminary checks by \eqref{regular}, $Q=o(\eps)$ and $|S'|\le6/(\ee y)$ on the original disc.

After these checks the derivative of $S$ is bounded below at $t_0$. On a small fixed disc the derivatives of both $S$ and $S-Q$ differ from $S'(t_0)$ by less than half its modulus. Integration along chords proves injectivity there. Linear comparison on a circle of radius $C\eps$ for a large constant $C$ gives a simple zero $t_b$ of $S$. The Newton error squares at each step up to a bounded factor, by Taylor's formula. Hence $u-t_b=O(\eps^8)=O(X^{-1})$.

Put $\zeta=\ee^{\ii Dt_b}$. On a disc of radius $C'|\zeta|$ around $t_b$, $Q^{(j)}\ll|\zeta|\log^j X$ for $0\le j\le2$. Rouch\'e's theorem with $C'$ large gives the unique local zero $t_G$ of $S-Q$. Taylor expansion first gives $t_G-t_b=Q(t_b)/S'(t_b)+O(|\zeta|^2\log X)$. Substitution in the linear term of $Q$ and the quadratic term of $S$ gives
\begin{equation}\label{quadratic}
 t_G=u+P+R+O(|\zeta|^3\log^2 X+X^{-1}).
\end{equation}
Replacing $t_b$ by $u$ costs $O(X^{-1})$ since the correction functions have bounded first derivatives.

Fix the first four norms. Write $h=u-t_0$ and $z_0=\exp(\ii u\log(W_0/M)/2)$. A wrong decision requires $|h|\asymp\eps$. We have $X^{-1/2}\ll|z_0|\asymp|\zeta|\ll X^{-3/20}$. Divide $|h+P+R|^2-\eps^2$ by $8|h||z_0|/|S'(u)|$. A wrong decision forces the quotient to have modulus
\[
 \ll |z_0|^2\log^2 X+X^{-1}/|z_0|\ll X^{-2/7}.
\]
As a function of $\ell$ the quotient has the form
\[
 b_0+\ee^{-\sigma\ell}\cos(\omega\ell+\phi)+o_{C^3}(1),
 \qquad \sigma=\im u/2,\quad\omega=\re u/2 .
\]
Indeed $B_+(u)=1+b_1\ee^{(-\sigma+\ii\omega)\ell}$ with $b_1\ll X^{-1/40}$. The cross term with $P$ gives the cosine, since $(5/B_+-1)/4=1+O_{C^3}(X^{-1/40})$. The $R$ and square terms after normalization are $O_{C^3}(|z_0|\log X+|z_0|/|h|)$.

The first two derivatives of the damped cosine cannot vanish together, uniformly in phase, since $\omega$ stays in a compact subset of $(0,\infty)$. A bounded subdivision and the one-dimensional estimate in Lemma~\ref{fold} confine errors to a fixed number of intervals of total length $O(X^{-1/7})$. Each quadruple costs $O(1+W_0 X^{-1/7})$ integers. There are $O(X^{9/16})$ quadruples and $\sum W_0\ll X\log^4 X$. Thus the total is
\[
 O(X^{9/16}+X^{6/7}\log^4 X)=o(X^{7/8}/\log^2 X).
\]

\section{The sign and size of the oscillation}\label{osc}
For the triple $9,49,49$ it remains to consider $|V/V_0-1|\ll\eps\log X$. Put $\xi=\ee^{\ii dt_0}$. On the relevant disc,
\[
 |Z(t)|\ll X^{-y/2+1/4}\ll\eps X^{-1/40},\qquad |\xi|\asymp\eps.
\]
After division by $B_+$ the root equation becomes
$1+2\ee^{\ii Lt}+\ee^{\ii dt}=O(\eps^2 X^{-1/40})$.
For $h=t_{\rm root}-t_0=O(\eps)$ expand $1-\ee^{\ii Lh}+\xi\ee^{\ii dh}$ twice, substituting the linear approximation in the second-order terms. This gives
\[
 h=\frac{\xi}{\ii L}\left(1+(d/L-1/2)\xi\right)
     +O(\eps^3\log^2 X+\eps^2 X^{-1/40}).
\]
Using $|\xi|=L\eps(V/V_0)^{-y/2}$ we obtain
\[
 \frac{|h|}{\eps}-1=-\frac y2\frac{V-V_0}{V_0}
 +\eps(d_0-L/2)\cos(xd_0)+O(\eps X^{-1/40}).
\]
The displayed linear part vanishes at $V_1$. The uncertain band of width $O(V_0\eps X^{-1/40})$ contributes $O(X^{7/8-1/40}+X^{1-a})$ even on counting integers. This proves \eqref{K1}.

Let $J=|V_1-V_0|$ and again $T=X/21609$. The difference between the two nested explicit families counts the smaller prime ideal in this interval and the larger in $[T/V,20T/V]$. The norms are strictly separated for large $X$. If $J<V_0^{0.588}$, both the integer upper bound $O((1+J)X/V_0)$ and the predicted contribution are absorbed by $O(E_X/\log X)$, since
\[
 7/12+1/500<0.588<1-y/2=1-1/(8a).
\]
For larger $J$, apply \cite[Theorem 1.1]{TZ} to the progression $1\bmod4$ with margin $1/500$. The unique nonprincipal character modulo four has positive $L$-function on the positive real axis by its alternating series. Thus the exponent is $7/12$ and the main-term multiplier is one. The factor $1/\varphi(4)$ in the length condition is absorbed by the strict exponent margin. Removing the logarithmic weight and counting both ideals over each split prime gives
\[
 \frac{J}{\log V_0}(1+O(\log^{-2}X))
\]
prime ideals, as the $O(\sqrt{V_0})$ inert contribution and endpoint changes are negligible. The larger prime ideal has $19T/(V_0\log(T/V_0))(1+O(1/\log X))$ choices uniformly. Multiply by four and use
\[
 (V_1-V_0)/V_0=(\eps/y)(\log V_0-\log9-L)\cos(xd_0).
\]
Raising the cutoff decreases the count. Since $\log(T/V_0)=(1-a)\log X+O(1)$, \eqref{K1} and the triangle inequality for symmetric difference give \eqref{signed} and \eqref{unsigned}.

\subsection{Proof of the opening examples}\label{examples}
Take $(M,N,U,V,W)=(9,49,49,v,v)$ and $X=21609v^2$. With $\nu_{jk}=D+d_j-d_k$ set
\[
 T_2=\tfrac12\eps^2\sum_{j\ne k}\nu_{jk}^2\exp(-\nu_{jk}(y-\eps)).
\]
This bounds the Taylor remainder of $G$ on the circle. The entries below are outward enclosures, reproducible with the interval script supplied with this paper.
\begin{center}
\begin{tabular}{rrrrl}
\toprule
$v$& $|G(t_0)|$ & $\eps |G'(t_0)|$ & $T_2$ & zeros in disc\\
\midrule
97 & $(.827,.828)$ & $(.134,.135)$ & $<.047$ & none\\
65537 & $(.0235,.0236)$ & $(.0297,.0298)$ & $<.0011$ & one simple\\
\bottomrule
\end{tabular}
\end{center}
The exponential factor in $G(t)=\ee^{\ii Dt}H_\alpha(t)$ never vanishes.
For $v=97$ the constant term dominates on the circle, since
$.827>.135+.047$. For $v=65537$ the linear term dominates,
since $.0297>.0236+.0011$. Rouch\'e's theorem therefore gives the stated
counts with multiplicities. Both examples use $V=W$ and the finite
bounds in the table. The asymptotic transition analysis uses separated
norms $V\asymp X^a$ and $W\asymp X^{1-a}$.

\appendix
\section{An upper bound for the resonant mass}\label{certificate}
The bounds $N\le16M$, $U\le36M$ obtained from \eqref{gap} apply to exact resonances without limiting errors. Fix $M,N$ and put $T_1=-1-z(d_2)$, $u=d_3$, $v=d_4$, $w(u)=T_1-z(u)$. We need $w(u)=z(v)$. Since $xu\le x\log(36)/2<3\pi$, there are at most three values at which $z(u)$ is collinear with $T_1\ne0$. On each of the at most four intervening intervals,
\[
 \Psi(u)=\arg w(u)+(x/y)\log|w(u)|,\qquad
 \Psi'(u)=(y+x^2/y)\frac{\im(z(u)\overline{T_1})}{|w(u)|^2}.
\]
Thus $\Psi$ is strictly monotone and the argument varies over at most $\pi$, since $w$ stays in one half-plane bounded by the line through $T_1$ and zero. Assign nonzero endpoints to adjacent intervals. Within a band
$N(49/9)^j\le V<N(49/9)^{j+1}$, $j\ge0$, the logarithmic terms at two solutions differ by less than $xL=\pi$. Their $\Psi$ values belong to $2\pi\Z$, hence agree. Strict monotonicity determines $u$ and the modulus determines $v$. At most four pairs occur per band, giving $\sum_{U,V}1/(UV)\le4\cdot49/(40N^2)$.

\subsection{Finite exclusion}
We detail the computation so that only elementary functions and integer comparisons are required. Let
\[
 Z_P=P^{\ii t_0/2},\quad T(b)=b^{1/2-\ii\pi/(2\log2)},\quad
 R_0=-Z_M-Z_N-Z_U .
\]
A solution has $R_0=T(|R_0|^2)$, an identity preserved by multiplication by $-2$ since $T(4b)=-2T(b)$.

Use $Q_0=2^{48}$ and $H_0=2^{14}$. Tabulate the real and imaginary parts of $Z_P$ for $P\in\PP$, $P\le72000$, and of $T(j/H_0)$ for $H_0/4\le j\le2H_0$, each to within one unit of $1/Q_0$. The supplied table has 3580 and 28673 entries respectively. A separate interval check at 160 bits verifies every scaled component within $3/4$ of its stored integer. The supplied integer verifier independently evaluates logs by reduction to $[1,2]$ and 57 terms of $2\operatorname{arctanh}((x-1)/(x+1))$, uses Machin's formula for $\pi$ and a degree 105 exponential after angle reduction. The interval check alone suffices for the table.

Loop over $M\le2000$, $M\le N\le16M$, $N\le U\le36M$ in $\PP$. Form the table approximation to $R_0$. Reject maximum absolute component at least one, since $|Z_V|<0.76$. Retain components of maximum size below $2^{-31}$ for direct inspection. Otherwise multiply by $(-2)^j$, $0\le j\le30$, to place the maximum in $[1/2,1)$. Write $r$ for the result and $b=|r|^2$. Then $1/4\le b<2$, and the error in the squared modulus is at most $30\cdot2^j/Q_0$ by expansion.

Interpolate the adjacent values of $T$ linearly at $b$, truncating the fractional weight to 24 binary places and the result toward zero on the table grid. On $[0.24,2.01]$ one has $|T'|<6$, $|T''|<55$ by differentiation. The interpolation error is at most $55/(8H_0^2)$, weight truncation costs at most $6/(H_0 2^{24})$, and table and final rounding cost at most $3/Q_0$. Including input errors, every genuine solution must pass the componentwise test
\[
 |r-\widetilde T(b)|_{\infty}\le256\cdot 2^j/Q_0+16/H_0^2 .
\]
The supplied Python program evaluates these products exactly.
For the scaled components $m,n$ it extracts the truncated grid coordinate
$\lfloor(m^2+n^2)/2^{58}\rfloor$ by dividing each component into two
base-$2^{24}$ digits and propagating carries. The low digits are nonnegative
and the high digits are signed. For interpolation it multiplies the 24-bit
weight by the difference of adjacent table entries, whose modulus is
at most $6Q_0/H_0+2$. The intermediate products therefore fit in signed
64-bit integers. Of $203\,351\,153$ triples only $(9,49,49)$ and $(709,1297,2137)$ remain. The first has $R_0=0$. In the second $|R_0|>1/10>|Z_{2137}|$, contradicting $V\ge U$.

\subsection{Summing the tail}
Each quadruple yields at most $2^4$ ideals. The band bound gives
\[
 c_{\RR}\le\frac{392}{5}\sum_{\substack{M>2000\\M\in\PP}}\frac1M
 \sum_{\substack{N\ge M\\N\in\PP}} N^{-3}.
\]
Truncate both sums at $K=5\,000\,000$. The lost double sum before multiplication is at most $11/K^2$, using $\sum_{M\le K}M^{-1}<20$, $\sum_{N>K}N^{-3}\le1/(2K^2)$ and $\sum_{N\ge M}N^{-3}\le M^{-3}+1/(2M^2)$. The verifier traverses $\PP$ in decreasing order, adding $N^{-3}$ to the inner sum and its current value divided by $M$ to the outer one, rounding each increment up in units of $10^{-30}$. Including the tail and the prefactor gives less than $1.809\cdot10^{-8}$. Since $\log((1-a)/a)>0.81$, the asserted fraction follows from \eqref{eqs} and \eqref{eqm}.

\section*{Reproducibility}
The directory \texttt{anc/} in the source archive contains the verification programs,
the table and candidate list for Appendix~\ref{certificate}, and the run logs.
The instructions in \texttt{anc/README.txt} cover the interval estimates in
Section~\ref{examples}, the phase checks for Corollary~\ref{cycle} and the finite
calculation bounding $c_{\RR}$. The phase identities follow algebraically from
\eqref{threshold} and \eqref{move}.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the two contrasting Gaussian factorizations for the opening examples and requested a corollary giving the exact multiplicative period of the leading signed oscillation.

OpenAI's ChatGPT and Codex assisted with the mathematical analysis, proof review, verification programs, numerical checks and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}